\documentclass{amsart}
\usepackage{amssymb}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\Z}{\mathbb Z}

\newcommand{\cont}{\operatorname{cont}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\SU}{\mathrm{SU}}

\title[Schaper numbers for three columns]{Schaper numbers for partitions with at most three columns}
\author{Luka Buttigan}
\email{luka.buttigan@outlook.com}
\date{18 December 2026}
\begin{document}
\begin{abstract}
We compute the first Smith factor of the integral Specht form for every partition with at most three columns. The formula uses least common multiples of two intervals of consecutive integers. For a given prime $p$ it gives the Schaper number in $O(1+\log_p(a+2))$ arithmetic operations, where $a$ is the longest column. The proof reduces the Gram entries to coefficients of three binary brackets. A binomial identity removes the last alternating sum. For rectangles the formula also gives the least common denominator of the tensor averages over $\SU(3)$ and proves that a bound from partial determinant derivatives is sharp at width three.
\end{abstract}
\maketitle

\section{The formula}

Give the row tabloids of shape $\lambda$ the orthonormal form. Let $g(\lambda)$ be the positive gcd of all pairings in the integral Specht lattice $S^\lambda_{\Z}$ with the restricted form. Equivalently, $g(\lambda)$ is the first Smith factor of its Gram matrix. For a prime $p$ the Schaper number $\nu_p(\lambda)$ is $v_p(g(\lambda))$. Thus one integer answers the divisibility question for every prime.

Write $L[u,v]=\lcm(u,u+1,\dots,v)$ for $1\le u\le v$. Let
\[
 a\ge b\ge c\ge0,\qquad
 \lambda=(3^c,2^{b-c},1^{a-b}),\qquad \lambda'=(a,b,c),
\]
omitting zero parts. In particular $a,b,c$ are the column lengths of $\lambda$. Set
\[
 \alpha=a-b+1,\quad \beta=b-c+1,\quad
 \Delta=\alpha\beta(\alpha+\beta).
\]
Our formula involves just $c+1$ pairs of intervals. Define
\begin{equation}\label{denom}
 \Lambda(a,b,c)=\lcm_{\alpha+\beta\le z\le a+2}
 \left(z\,L[\beta,z-\alpha]\,L[\alpha,z-1]\right).
\end{equation}

\begin{theorem}\label{main}
For $\lambda$ as above,
\[
 g(\lambda)=\frac{(a+2)!(b+1)!\,c!}{\Lambda(a,b,c)}.
\]
The last Smith factor for the transposed partition $\lambda'$ is
$\Lambda(a,b,c)/\Delta$.
\end{theorem}

\begin{example}
Take $(a,b,c)=(5,4,3)$. Both lower endpoints are $2$. The four terms in \eqref{denom} are $48,360,4320,25200$. Their lcm is $151200$. Thus the first factor for $(3,3,3,2,1)$ is $24$ and the last factor for $(5,4,3)$ is $9450$.
\end{example}

Fayers \cite[Proposition 3.6]{Fa} expressed the pairing of two polytabloids as a signed count of edge colourings. Jolliffe and Martin \cite{JM} used this description to study the first layers of the Schaper filtration. For partitions with at most two columns, Westrem \cite[Chapter 2]{Westrem} gives a combinatorial formula for the Schaper number. Setting $c=0$ in Theorem~\ref{main} gives $g(\lambda)=(a+1)!/L[a-b+1,a+1]$.

For a rectangle $(m^r)$, fixing the degree $r$ and increasing the width $m$ leads to a stabilization problem studied by Ercan \cite[Section 3.2]{Ercan} and McBee \cite{McBee}. We fix the width at three and let the degree vary. In Section~\ref{rect} we show that the minimum of the bounds in \cite[equation (1)]{McBee} gives the exact answer at this width for every degree. We also obtain a denominator formula for the $\SU(3)$ Haar projector. This averaging problem was the starting point of the calculation.

\section{From the Gram form to three brackets}

For a polynomial $P$ with integer coefficients, write
\[
 [P]_M=M![X^M]P,\qquad M!=\prod_{i,j} M_{ij}!.
\]
Here $M$ is an array of nonnegative exponents. Call $[P]_M$ a divided coefficient. It is the value of the corresponding partial derivative at zero. Write $\cont(P)$ for their nonnegative gcd. For a family of polynomials, we take the gcd over the whole family.

Let $X$ be a $3$ by $3$ matrix of indeterminates and let $D_j$ denote its leading principal minor of size $j$. For brevity put $s=b-c$ and $t=a-b$.

\begin{lemma}\label{gram}
We have
\[
 g(\lambda)=\cont\bigl(D_3^c D_2^s D_1^t\bigr).
\]
\end{lemma}
\begin{proof}
Here is the signed colouring argument in coefficient form. For two tableaux on the same set of labels, put a labelled edge from $i$ to $j$ for each entry in column $i$ of the first tableau and column $j$ of the second. Let $M_{ij}$ count these edges. A common row tabloid in the two polytabloids assigns each edge to a row. A row of length $k$ uses each of the first $k$ columns on either side exactly once, so it specifies a permutation of $\{1,\ldots,k\}$.

The product of the signs in the two polytabloids differs from the product of the row permutation signs by a fixed sign. Indeed, order the labels by column and then by place in the column on each side. The two column permutations reorder the labels by assigned row within each column. The change to row order is fixed by the shape, and the change between the two resulting row orders is the product of the row permutations.

For a given sequence of row permutations with incidence array $M$, the labels in each cell can be assigned in $M_{ij}!$ ways. Thus the pairing is the indicated divided coefficient up to sign. Conversely, every table with the prescribed column lengths as both sets of margins occurs by labelling its edges and placing them in the two tableaux. Other tables have zero coefficient. All polytabloids together generate the integral lattice, so their pairings give the required gcd.
\end{proof}

Denote the top two entries in the three columns of $X$ by the vectors $x,y,z$. For such vectors put $[x,y]=x_1y_2-x_2y_1$. Expanding $D_3^c$ in the third row gives the following family in six variables.
\begin{equation}\label{family}
 F_{A,h,C}=x_1^t[x,y]^A[y,z]^h[z,x]^C,\qquad
 A+C+h=b,\quad A\ge s .
\end{equation}
In fact the exponents in the third row are $h,C,A-s$. Their factorials cancel the denominator of the multinomial coefficient. Distinct triples have different third rows. Hence $g(\lambda)$ is $c!$ times the content of \eqref{family}.

\section{Eliminating the middle bracket}

For $0\le i\le c$ put $n=b-i$. Define
\begin{equation}\label{base}
 E(i,d,u)=\frac{(b+1)!}{(n+1)!}\,i!\,d!(n-d)!(t+u)!(n-u)!,
 \qquad 0\le d\le c-i,\quad 0\le u\le n .
\end{equation}
The two indices $d$ and $u$ vary independently. This is the point that will produce the two intervals in \eqref{denom}.

\begin{proposition}\label{boundary}
The content of the family \eqref{family} equals $\gcd_{i,d,u} E(i,d,u)$ over the ranges in \eqref{base}.
\end{proposition}

\begin{proof}
Consider the operator
\[
 T=\partial_{y_1}\partial_{z_2}-\partial_{y_2}\partial_{z_1}.
\]
It kills $x_1^t[x,y]^A[z,x]^C$, since the two cross derivatives agree. Its commutator with multiplication by $[y,z]$ is $2$ plus the Euler operator in $y,z$. It follows, by summing the commutators over the $h$ factors, that
\[
 T F_{A,h,C}=h(A+C+h+1)F_{A,h-1,C}\qquad(h>0).
\]
Consequently the polynomials obtained by applying $T^i$ to the initial family, apart from zeros, are
\begin{equation}\label{scale}
 \frac{(b+1)!}{(n+1)!}\frac{(i+h)!}{h!}F_{A,h,C},
 \qquad A+C+h=n,\quad A\ge s .
\end{equation}
All the divided coefficients in \eqref{scale} are integral combinations of the original ones.

It suffices to keep the coefficients of \eqref{scale} in which either $y_1$ or $z_2$ is absent. To see this, let $P$ be a polynomial in \eqref{scale}. If both variables occur, remove one copy of each from the exponent array to obtain $M$. The coefficient we started with is the sum of $[TP]_M$ and the divided coefficient of $P$ obtained by adding $y_2z_1$ to $M$. The latter has a smaller exponent of $y_1$. The former has one fewer middle bracket, or is zero. Induction first on $h$ and then on the exponent of $y_1$ proves the assertion. This step uses divided coefficients so that neither replacement requires division.

We now compute these two boundary families. We ignore signs when listing the generators of the integer ideal.

\smallskip
\noindent\emph{The boundary $y_1=0$.}
Set $d=C$. Up to sign the polynomial before scaling becomes
\[
 x_1^{t+A} y_2^{A+h} z_1^h [z,x]^d .
\]
Choose $v$ factors $z_1x_2$ in the last power. The binomial coefficient cancels the factorials of $x_2$ and $z_2$, leaving
\[
 d!(n-d)!(t+A+d-v)!(h+v)! .
\]
After scaling, this is $\binom{i+h}{h}E(i,d,A+d-v)$. In particular, when $h=0$ we obtain the entries with $n-d\le u\le n$.

\smallskip
\noindent\emph{The boundary $z_2=0$.}
Set $d=C+h$, so $A=n-d$. Before scaling we have, up to sign,
\[
 z_1^d y_2^h x_2^C x_1^t [x,y]^A .
\]
Choose $u$ factors $x_1y_2$ in the last power. The exponent of $y_2$ is $u+h$ and that of $x_2$ is $n-h-u$. After including the scale, the result is
\begin{equation}\label{mixed}
 R=\frac{(b+1)!}{(n+1)!}(i+h)!\,d!(n-d)!(t+u)!(n-h-u)!
       \binom{u+h}{h}.
\end{equation}
For $h=0$ this gives $E(i,d,u)$ for $0\le u\le n-d$. The two boundaries at $h=0$ thus give every entry of \eqref{base}.

For $h>0$ the remaining entries satisfy
\begin{equation}\label{relation}
 R=\sum_{j=0}^h(-1)^{h-j}
      \binom{i+h}{h-j}\binom dj E(i+j,d-j,u).
\end{equation}
All the indices on the right are allowed since $h\le d$ and $u\le n-d$. To check the identity, substitute \eqref{base} and cancel the common factorials. What remains is
\[
 \binom{u+h}{h}=\sum_{j=0}^h(-1)^{h-j}
       \binom{n+1}{j}\binom{n-u-j}{h-j}.
\]
This follows by taking the coefficient of $X^h$ in
$(1+X)^{n+1}(1+X)^{-(n-h-u+1)}$. Thus every scaled boundary coefficient is an integral combination of the entries with $h=0$, proving the proposition.
\end{proof}

\section{Proof of the formula}

We use the following interval version of the binomial lcm identity. For a full row, the second equality is Farhi's identity \cite{Far}.

\begin{lemma}\label{partial}
For $0\le k\le N$,
\[
 \begin{aligned}
 \gcd_{0\le j\le k} j!(N-j)!
   &=\frac{(N+1)!}{L[N+1-k,N+1]},\\
 \lcm_{0\le j\le k}(N+1)\binom Nj&=L[N+1-k,N+1].
 \end{aligned}
\]
\end{lemma}
\begin{proof}
Divide the entries of the gcd by $(N+1)!$. Integration by parts and the binomial theorem give
\[
 \frac{j!(N-j)!}{(N+1)!}
  =\int_0^1 x^{N-j}(1-x)^j\,dx
  =\sum_{d=0}^j(-1)^{j-d}\binom jd\frac1{N+1-d}.
\]
The coefficient matrix is lower triangular over $\Z$ with ones on the diagonal. The two lists therefore generate the same additive subgroup of $\mathbb Q$. The reciprocals generate $L[N+1-k,N+1]^{-1}\Z$. This proves the first equality, and taking complementary divisors of $N!$ gives the second.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Fix $i$ and recall $n=b-i$. In \eqref{base}, apply Lemma~\ref{partial} first with $j=d$ and $N=n$, then with $j=n-u$ and $N=n+t$. Since the two indices vary independently, the gcd of their products is the product of their gcds. Hence
\[
 \gcd_{d,u} E(i,d,u)
 =\frac{(b+1)!\, i!(a+1-i)!}
  {L[\beta,b+1-i]\,L[\alpha,a+1-i]} .
\]
Multiply by $c!$ and take the gcd over $i$. With common numerator
$P=(a+2)!(b+1)!c!$, the resulting denominator is
\begin{equation}\label{precursor}
 \lcm_{0\le i\le c}
 (a+2)\binom{a+1}{i} L[\beta,b+1-i]\,L[\alpha,a+1-i].
\end{equation}
Every denominator before taking the lcm divides $P$.

Write the two interval lcms as a choice of integers $x,y$ in the respective intervals, followed by taking the lcm of all products. This is valid prime by prime. For fixed $x,y$, the index $i$ now ranges from zero to
$\min(b+1-x,a+1-y)$, which is at most $c$ since $x\ge\beta$.
By the second part of Lemma~\ref{partial}, taking the lcm of the first two factors in \eqref{precursor} gives the lcm of all $z$ with
\[
 \max(\alpha+x,1+y)\le z\le a+2 .
\]
Reordering the resulting triples by $z$ gives precisely \eqref{denom}. This proves the assertion about $g(\lambda)$.

By the conjugate-partition identity of K\"unzer and Nebe \cite[Corollary 4.3]{KN}, the first Smith factor for $\lambda$ times the last one for $\lambda'$ equals the hook product. The hook product for the three rows $a,b,c$ is $P/\Delta$. This proves the second assertion.
\end{proof}

\section{Computing one Schaper number}

One need not form any large factorial or lcm to compute the answer at a single prime. For an interval of positive integers put
\[
 V_p(l,u)=\max\{j\ge0:\ p^j\lfloor u/p^j\rfloor\ge l\}.
\]
This is the largest valuation in the interval. For each $k$ with $p^k\le a+2$ put $z_k=p^k\lfloor(a+2)/p^k\rfloor$.

\begin{corollary}\label{fast}
The valuation of $\Lambda$ is
\[
 \max_{k:\ z_k\ge\alpha+\beta}
 \bigl(k+V_p(\beta,z_k-\alpha)+V_p(\alpha,z_k-1)\bigr).
\]
The Schaper number is the sum of the factorial valuations at $a+2,b+1,c$ minus this maximum. For $p\le a+2$ it can be computed in $O(1+\log_p(a+2))$ arithmetic operations on integers of $O(\log(a+2))$ bits.
\end{corollary}
\begin{proof}
Each candidate is at most $v_p(\Lambda)$, since $p^k$ divides $z_k$. Conversely, take a maximizing $z$ in \eqref{denom} and set $k=v_p(z)$. Replacing $z$ by $z_k$ can only enlarge the two intervals and preserves divisibility by $p^k$.

List the powers of $p$ through $a+2$. Scan $k$ in increasing order and stop once $z_k<\alpha+\beta$. The endpoints $z_k$ are nonincreasing. For each interval, start at the largest power and move down the list until that interval contains a multiple of the power. Neither pointer ever moves back up. This bounds the total number of divisions. Legendre's formula gives the three factorial valuations within the same bound. Larger primes contribute zero.
\end{proof}

\section{Rectangles and colour averages}\label{rect}
For $a=b=c=r$ put $L_i=L[1,i]$ and $P_r=r!(r+1)!(r+2)!$. Theorem~\ref{main} gives
\begin{equation}\label{rectangle}
 G_r=g((3^r))=\frac{P_r}{\Lambda_r},\qquad
 \Lambda_r=\lcm_{0\le i\le r}(i+2)L_{i+1}^2 .
\end{equation}
Equivalently, $G_r$ is the gcd of the signed counts of proper edge colourings of labelled $r$-regular bipartite multigraphs with three vertices on each side and $r$ named colours. At each vertex fix an ordering of its incident edges. The weight of a colouring is the product of the signs of its colour lists. This is Lemma~\ref{gram} for a rectangle, with the rows as the colours.

\subsection{Partial determinant derivatives}
For nonnegative $n_0,n_1,n_2,n_3$ summing to $r$, put $b_j=\sum_{l=0}^j n_l$ and
\[
 C(n_0,n_1,n_2,n_3)=
 \frac{P_r (n_0!)^3(n_1!)^2 n_2!}
      {b_0!(b_1+1)!(b_2+2)!}.
\]
These integers give the width-three case of the chain bound in \cite[equation (1)]{McBee}. A shorter chain is padded with zeros on the right.

\begin{corollary}
For every $r$,
\[
 G_r=\gcd_{n_0+n_1+n_2+n_3=r}C(n_0,n_1,n_2,n_3)
     =\gcd_{0\le u\le i\le r}C(u,i-u,0,r-i).
\]
In particular a minimizing chain at any prime can be chosen with $n_2=0$.
\end{corollary}
\begin{proof}
For completeness, apply the leading $k$ by $k$ minor of the derivative matrix $n_k$ times to $(\det X)^r$, in the order $k=3,2,1$. On a power $(\det X)^l$ the minor gives the factor $l(l+1)\cdots(l+k-1)$, lowers the exponent by one, and leaves the complementary trailing minor \cite[Theorem 2.1]{CSS}. Previously extracted minors involve no variables touched by the later differentiations. The product of the scalar factors is $P_r/(b_0!(b_1+1)!(b_2+2)!)$.

In the remaining product of trailing minors take the antidiagonal of each factor. This is the unique choice minimizing the sum of $(i+j)^2$ over all chosen cells $(i,j)$, by the strict rearrangement inequality in each factor. The three antidiagonals are disjoint, so the resulting divided coefficient has absolute value $C(n_0,n_1,n_2,n_3)$. Integral differentiation preserves divisibility of divided coefficients by $G_r$.

For the specified subfamily, direct cancellation gives
\[
 C(u,i-u,0,r-i)=
 \frac{P_r}{(i+2)\left((i+1)\binom iu\right)^2}.
\]
Its gcd is $P_r/\Lambda_r$ by Lemma~\ref{partial}. This proves both equalities.
\end{proof}

\subsection{An exact denominator for the Haar projector}
Write $dU$ for Haar probability measure. Take the tensor basis induced by the standard basis of $\mathbb C^3$.

\begin{corollary}\label{haar}
The least positive integer clearing every entry of
$\int_{\SU(3)} U^{\otimes 3r}\,dU$ is $\Lambda_r/2$.
\end{corollary}
\begin{proof}
The polynomial
\[
 B(X)=\frac{1}{(3r)!}\int_{\SU(3)}
               \left(\sum_{i,j}X_{ij}U_{ij}\right)^{3r}\,dU
\]
is invariant under left multiplication of $X$ by $\SU(3)$. The differential of the action therefore annihilates $B$ on the complex span of its Lie algebra, namely $\mathfrak{sl}_3(\mathbb C)$. In particular $B$ is invariant under elementary unipotent matrices, which generate $\mathrm{SL}_3(\mathbb C)$. On invertible matrices, invariance and homogeneity give $B(X)=B(I)\det(X)^r$. This identity holds everywhere by polynomiality.

Applying $\det(\partial)^r$ to the integral gives one, whereas applying it to $\det(X)^r$ gives $P_r/2$ by the Cayley identity. Hence the entries of the average are precisely the divided coefficients of $\det(X)^r$ divided by $P_r/2$, with repetitions. Their numerators generate the ideal $G_r\Z$, and $\Lambda_r$ is even. Equation~\eqref{rectangle} gives the result.
\end{proof}

For example, set $N=r+2$, $k=\lfloor\log_p N\rfloor$ and $q=p^k$. For $k>0$ the exponent of $p$ in this denominator is
\[
 3k-2+\mathbf 1_{N\ge q+q/p}+\mathbf 1_{N\ge2q}-\mathbf 1_{p=2}.
\]
Indeed the expression to maximize before division by two is
$v_p(z)+2\lfloor\log_p(z-1)\rfloor$ for $2\le z\le N$. Below $q$ it is at most $3k-3$, and at $q$ it is $3k-2$. Above $q$ the first multiples of $p^{k-1}$ and $p^k$ occur at $q+q/p$ and $2q$. For $k=0$ the exponent is zero.

\section{Verification}

The proofs above do not use numerical data. The Lean and Python files are archived at \href{https://doi.org/10.5281/zenodo.25365595}{doi:10.5281/zenodo.25365595}. The Lean files verify the arithmetic part of Theorem~\ref{main}. We describe their precise input to make the boundary of the formalization explicit.

In \eqref{family} let $p,q$ be the exponents of $y_1,z_2$. Up to the sign $(-1)^{p+q+h}$, the ordinary coefficient is
\[
 [Y^pZ^q](1+Y)^A(1+Z)^C(1-YZ)^h .
\]
Indeed, if $v$ terms $y_1z_2$ are chosen in the middle bracket, the other two brackets must supply $p-v$ and $q-v$ occurrences respectively. The exponents in the $x$ column are $t+A+q-p$ and $C+p-q$. Thus the remaining multiplier for the divided coefficient, including the third row, is
\[
 c!\,(t+A+q-p)!(C+p-q)!\,p!(A+h-p)!\,q!(C+h-q)! .
\]
The theorem \texttt{ThreeColumns.content\_formula} states that a nonnegative integer divides every such weighted coefficient with admissible indices if and only if it divides the first quotient in Theorem~\ref{main}. The code proves the reduction and both divisibility directions. The identification with the Specht form, the conjugate-partition step, the complexity bound and the applications in Section~\ref{rect} are proved in the text.

As separate checks, direct polynomial multiplication gives the same gcd for all $1,728$ choices $0\le c,s,t\le11$. Direct row-tabloid calculations agree for all shapes with exactly three columns and at most nine boxes. In L\"ubeck's tables \cite{Luebeck} for sizes $6$ through $43$, all $188$ applicable first factors and $188$ applicable last factors agree. The two sets of comparisons are related by conjugation.

\subsection*{Use of artificial intelligence}
OpenAI Codex was used extensively to develop the conjecture and the proof, search the literature, write the manuscript, and produce the Lean and Python files.

\bibliographystyle{amsplain}
\bibliography{main}
\end{document}